\documentclass[12pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,xcolor}
\usepackage[a4paper,top=26mm,bottom=25mm,left=24mm,right=24mm,headheight=17pt,headsep=7.5mm]{geometry}
\definecolor{navy}{HTML}{15374B}
\definecolor{jade}{HTML}{00665C}
\definecolor{slate}{HTML}{486277}
\usepackage[unicode,colorlinks=true,linkcolor=jade,citecolor=jade,urlcolor=jade,
pdftitle={An explicit height threshold for the three-term Erdos--Woods problem (Erdos 850)},pdfauthor={}]{hyperref}
\makeatletter
\def\ps@height{%
 \def\@oddhead{\vbox{\color{slate}\small
 \hbox to\textwidth{\textsc{Three consecutive integers}\hfil Erd\H{o}s--Woods \enspace / \enspace Problem 850}%
 \vskip 4pt\hrule height .25pt}}%
 \let\@evenhead\@oddhead
 \def\@oddfoot{\hfil\color{slate}\small\thepage\hfil}\let\@evenfoot\@oddfoot
 \def\sectionmark##1{}\def\subsectionmark##1{}}
\makeatother
\newtheorem{thm}{Theorem}
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\secnew}[1]{\clearpage\section{\color{navy}#1}}
\newcommand{\hd}[1]{\par\medskip\noindent{\bfseries\color{jade}#1}\enspace}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\supp}{\operatorname{Supp}}
\newcommand{\len}{\mathcal L}
\newcommand{\HH}{\mathcal H}
\newcommand{\KK}{\mathcal K}
\newcommand{\JJ}{\mathcal J}
\newcommand{\GG}{\mathcal A}
\newcommand{\Z}{\mathbb Z}

\newcommand{\F}{\overline{\mathbb F}_p}
\newcommand{\eps}{\varepsilon}

\newcommand{\code}[1]{{\small\texttt{#1}}}
\newcommand{\Uref}[2]{\href{#1}{{\small\textsf{#2}}}}
\newcommand{\nlim}{31\,403\,743}
\newcommand{\centerH}{2^{\nlim}}
\newcommand{\erw}{Erd\H{o}s--Woods}
\allowdisplaybreaks[1]
\begin{document}
\thispagestyle{empty}
\noindent{\small\color{jade}\bfseries NUMBER THEORY \quad / \quad PREPRINT\hfill 21 DECEMBER 2026}
\par\vspace{6mm}
\noindent{\LARGE\bfseries\color{navy}An explicit height threshold for the three-term\\[4pt]
Erd\H{o}s--Woods problem (Erd\H{o}s \#850)\par}
\vspace{4mm}
\noindent{\small\textbf{Abstract.} We give an explicit height cutoff for the three-term Erd\H{o}s--Woods problem. Using the fixed-parameter length comparison stated in the paper, we prove that $\operatorname{rad}(N^3-N)>N^{2501/2500}$ whenever $\log N\ge 2^{31\,403\,743}$. Consequently, any two distinct triples with matching prime divisors term by term have larger centre $N$ satisfying $\log N<2^{31\,403\,743}$. The same bound holds under one-sided inclusion of the prime supports. The proof encodes the prime exponents in six blocks and constructs a polynomial in length-two Witt coordinates for the roots $0,1,-1$. A joint count of three vanishing orders gives a single application of the length comparison. We give the parameter estimates for this specialization of the method of Alp\"oge, an anonymous collaborator and Claude.\par}
\medskip
\noindent{\footnotesize\textbf{2020 Mathematics Subject Classification.} 11D75, 11N25, 11G50.}

\section{\color{navy}The threshold}
For a positive integer $n$ write $\supp(n)=\{p\text{ prime}:p\mid n\}$ and
$\rad(n)=\prod_{p\in\supp(n)}p$. Use natural logarithms. We number the entries of a triple by the offsets $-1,0,1$ from its centre. Erd\H{o}s problem 850 asks whether these three ordered prime supports determine the centre \cite{EP}.

\begin{thm}\label{main}
With the fixed-parameter length comparison of Section~\ref{comparison}, for every integer $N\ge2$,
\[
 \boxed{\quad \log N\ge \centerH\quad\Longrightarrow\quad
           \rad(N^3-N)>N^{2501/2500}.\quad}
\]
\end{thm}

\begin{cor}\label{woods}
Suppose $2\le M<N$ and $\supp(N+i)\subseteq\supp(M+i)$ for $i=-1,0,1$. Then $\log N<\centerH$. In particular this holds for any counterexample to three-term \erw\ injectivity.
\end{cor}
\begin{proof}
Every prime dividing $N^3-N$ divides one of $N+i$ and hence the corresponding $M+i$. Their squarefree product divides $N-M<N$, which contradicts Theorem~\ref{main} above the cutoff.
\end{proof}

The bound concerns the larger centre, with no hypothesis on the location of the smaller triple. For a counterexample it gives $\log_2\log_2 H<24.90444$ with $H=\log N$. The finite interval below this cutoff is far beyond direct enumeration.

The proof has two parts. Sections~\ref{blocks}--\ref{finish} convert a small radical into incompatible upper and lower bounds on a single relative length. Sections~\ref{box}--\ref{last} give the parameter estimates for the comparison, starting from the intermediate bounds of \cite{AAC}. The numerical cutoff is calculated in \eqref{numeric}.

\secnew{Encoding the repeated part}\label{blocks}
Set $f(z)=z^3-z$. The arithmetic quantity we will put in one distinguished coordinate is a divisor $U$ of $f(N)$. It is useful to make $U$ large while keeping the number of variables small. The following finite calculation gives six variables with a uniform degree budget.

\begin{lemma}\label{blocklemma}
For every positive integer $n$ there is a set $\JJ$ of six positive integers containing $1$, with $\sum_{j\in\JJ} j\le35$, and there are positive integers $B_j$ such that
\[
 n=\prod_{j\in\JJ}B_j^j,\qquad
 U=\prod_{j\in\JJ}B_j^{j-1},\qquad
 \log U\ge \frac9{10}\big(\log n-\log\rad(n)\big).
\]
\end{lemma}
\begin{proof}
Use the following ten rows as a multiset. The repeated row has weight two.
\begin{center}
\begin{tabular}{@{}rrrrrr@{\qquad\qquad}rrrrrr@{}}
\toprule
1&2&3&4&5&9  &1&2&3&5&6&14\\
1&2&3&4&5&10 &1&2&3&6&8&9\\
1&2&3&4&7&8  &1&2&4&5&6&13\\
1&2&3&4&7&8  &1&2&4&5&7&13\\
1&2&3&5&6&13 &1&3&4&6&7&14\\
\bottomrule
\end{tabular}
\end{center}
For a row $A$, let $c_A(v)$ be the least number of summands from $A$, with repetition, adding to $v$. We claim that
\begin{equation}\label{coins}
                         \sum_A c_A(v)\le v+9\qquad(v\ge1).
\end{equation}
Starting with $c_A(0)=0$, compute $c_A(v)=1+\min_{j\in A,\ j\le v} c_A(v-j)$ up to $133$. This gives equality precisely for $1\le v\le11$ and $v=16$ in this range. For $r_A=\max A$, take as many parts $r_A$ as possible and then treat the remainder. The resulting bound on the left is
\[
 v\sum_A\frac1{r_A}+\sum_A\max_{0\le i<r_A}
       \left(c_A(i)-\frac{i}{r_A}\right)
       =\frac{15493v+265327}{16380}<v+9 \qquad(v\ge134).
\]
The recurrence and the two fractions are reproduced in \code{anc/check.py}.

For each row, decompose each prime exponent $v$ of $n$ optimally. Each occurrence of the part $j$ contributes one copy of that prime to $B_j$. Thus its exponent in $U$ is $v-c_A(v)$. By \eqref{coins} the mean over rows is at least $9(v-1)/10$. Multiply by the logarithm of the prime and sum before choosing a row. The resulting single row works simultaneously for all primes.
\end{proof}

Assume for contradiction that $H=\log N\ge\centerH$ and $\rad(f(N))\le N^{2501/2500}$. For the rest of the proof take $n=f(N)$ in Lemma~\ref{blocklemma}. Since $\log(1-N^{-2})>-1$, with $J=7H$ we get
\begin{equation}\label{mass}
 1.79964H-0.9\le\log U\le3H,\qquad
 \frac{1.79963}7\le d_w:=\frac{\log U}{J}\le\frac37 .
\end{equation}

\secnew{An auxiliary polynomial at three roots}\label{detector}
The second ingredient is a degree estimate for a polynomial with prescribed vanishing in length-two Witt coordinates. We use the differential method for Witt auxiliary forms of Pineda Montoya \cite[Sections 8 and 10]{PM}. We give the construction at the three finite roots so that the evaluation property and the degrees of the multipliers are explicit.

Let $p$ be an odd prime, and work over $\F$. Write $(z,u)$ for the coordinates of a length-two Witt vector. For the moment give $z,u$ the weights $1,p$, respectively. For $t\in\{0,1,-1\}$ define
\[
 s_t(z)=\frac{(z-t)^p+t-z^p}{p},\qquad
 I_t=((z-t)^p,u-s_t(z)).
\]
In this quotient and in the carry polynomials below, division by $p$ takes place in $\Z[z]$ or the appropriate integer polynomial ring before reduction. Witt translation of $(C_0,C_1)$ by the integer $t$ gives $(t+C_0,C_1+s_t(t+C_0))$.

\begin{lemma}\label{detlemma}
Let $d=500$, $b_0=866$ and $p>b_0$. For every $z_*\notin\{0,1,-1\}$ there exists $P_*\in\bigcap_t I_t^d$ with
\[
 \deg_u P_*\le b_0,\qquad
 \deg_{1,p}P_*\le p\mu+b_0,\qquad
 P_*(z_*,u)=1,\qquad
 \mu=\frac{b_0}{2}+\frac{3d(d+1)}{2(b_0+1)}=\frac{250387}{289}.
\]
The evaluation is an identity in $u$.
\end{lemma}
\begin{proof}
For $0\le b\le b_0$ consider the $\F[z]$-module $\mathcal V_b$ of elements of the intersection with $u$-degree at most $b$. Choose $s(z)$ congruent to $s_t(z)$ modulo $(z-t)^{pd}$ for all three roots. In powers of $u-s$ the coefficient of index $i$ must be divisible by every $(z-t)^{p(d-i)_+}$. These conditions are also sufficient. Thus a basis is
\[
              f(z)^{p(d-i)_+}(u-s)^i,\qquad 0\le i\le b .
\]
Its determinant in the monomial basis is $f(z)^{p\sum_{i=0}^b(d-i)_+}$.

For a row $\sum a_i(z)u^i$ use shifted degree $\max_i(\deg a_i+pi)$, with ties broken by the largest $i$. If two leading positions coincide, cancel the leading term of the larger row by a monomial multiple of the smaller. The ordered pair of shifted degree and leading position decreases, so these elementary basis changes terminate. The resulting leading positions are distinct. In any linear combination over $\F[z]$ the rightmost maximal term survives. The analogous leading product in the determinant comes only from the leading positions, since a permutation preserving total degree cannot lower one position without increasing another. Hence the mean shifted degree is
\[
                 p\mu_b,\qquad
       \mu_b=\frac b2+\frac3{b+1}\sum_{i=0}^b(d-i)_+ .
\]
\clearpage
For $b=b_0$ order the reduced basis by shifted degrees $h_0\le\cdots\le h_{b_0}$. Put
\[
           \partial=\partial_z-z^{p-1}\partial_u,\qquad
           \mathcal D=f(z)\partial .
\]
Since $s_t'=(z-t)^{p-1}-z^{p-1}$, the derivative $\mathcal D$ takes $u-s_t$ to $-f(z)(z-t)^{p-1}\in I_t$ and kills $(z-t)^p$. It preserves $\mathcal V_{b_0}$ and raises shifted degree by at most two.

If $h_{j+1}>h_j+2$, the span of the first $j+1$ rows over $\F(z)$ is stable under $\partial$, by the leading-term property. The $p$th iterate of a derivation is a derivation in characteristic $p$. Here $\partial^p(z)=0$ and $\partial^p(u)=-(p-1)!=1$, so $\partial^p=\partial_u$. The latter has one Jordan block on the polynomials of degree at most $b_0<p$. The invariant subspace of dimension $j+1$ therefore consists of the polynomials of $u$-degree at most $j$. Intersecting with the module shows that the first $j+1$ rows form a basis of $\mathcal V_j$.

This forces their mean degree $p\mu_j$ to be strictly smaller than $p\mu_{b_0}$. But $\mu_j=3d-j$ for $j<d$, and for $j\ge d$ one has
\[
   \mu_{j+1}-\mu_j=\frac12-\frac{3d(d+1)}{2(j+1)(j+2)} .
\]
Since $b_0(b_0+1)\le3d(d+1)\le(b_0+1)(b_0+2)$, this is impossible. All successive gaps are at most two. Averaging $h_{b_0}-h_i\le2(b_0-i)$ gives $h_{b_0}\le p\mu+b_0$. The determinant is nonzero at $z_*$, so a constant linear combination of the rows specializes to $1$ there.
\end{proof}

\hd{A bounded representation.}
From now on divide these degrees by $p$. Write
\[
 A_0=f(z)^p,\qquad A_1=f'(z)^p u+\frac{f(z^p)-f(z)^p}{p}.
\]
The second expression is the second Witt coordinate of $f(z,u)$. Its normalized degree is at most 3. Modulo $(z-t)^p$ it is $f'(z)^p(u-s_t(z))$, by expanding at the translated root. The roots are simple. The Chinese remainder theorem gives
$(A_0,A_1)=\bigcap_t I_t$ and $(A_0,A_1)^d=\bigcap_t I_t^d$.

Modulo $f(z)^{pd}$, the variable $A_1$ is an invertible affine change of $u$. Write $P_*=\sum_{i=0}^{b_0}a_i(z) A_1^i+f(z)^{pd}B$ with $\deg_z a_i<3pd$. For $i<d$, $f(z)^{p(d-i)}$ divides $a_i$. Every summand can thus supply $d$ factors from $A_0,A_1$. The summands before extraction have degree at most $3(d+b_0)$, and the remainder has the same bound by subtraction. We obtain
\begin{equation}\label{decomp}
              P_*=\sum_{i=0}^d C_i A_0^{d-i} A_1^i,\qquad
                          \deg C_i\le3b_0 .
\end{equation}
Here division of the remainder by $f(z)^{pd}$ subtracts $3d$ from its normalized degree. We will use the bound on the $C_i$ only after clearing denominators.

\secnew{The integral graph and the rational point}\label{graph}
Fix the parameters
\[
 \begin{gathered}
 e=2^{-22},\quad K=2^{600},\quad R=2^{960},\quad h=55,\quad B_0=48520,\\
 g=499,\quad \alpha=1/412000,\quad
 \tau_Y=1.00001/7,\quad \tau_S=\tau_Y/h,\quad \tau_i=1\quad(i\ne Y,S),\\
 a=3e,\quad \theta=6e,\quad c_0=6e,\quad c_1=30e,\qquad
 \gamma=B_0\tau_S\alpha+3e,\qquad g_*=g\alpha-43e .
 \end{gathered}
\]
Here $R$ is a scale parameter. Keep the six indices $\JJ$ and the integers $B_j$ from Section~\ref{blocks}, and put
\[
                   Q(X)=\prod_j X_j^j,\qquad
                   D(X)=\prod_j X_j^{j-1}.
\]
Use ten independent variables $Y,S,(X_j)_{j\in\JJ},T,V$ and three further coordinates on their integral graph
\begin{equation}\label{graphdef}
          r=\rho:=Y^3-YS^{2h}-Q(X),\qquad
          w=D(X),\qquad v=ST+D(X)V-1.
\end{equation}
The coordinates $Y,S,X_j,r$ have Witt length two. The coordinates $T,V,w,v$ have length one. This gives $2\cdot9+4=22$ scalar components. The graph has total degree at most $111$.

\hd{The grid.}
Take
\[
 M_0=\left\lceil111(2^{22}+3)/25\right\rceil=18\,622\,724,\qquad
 G_0=(40M_0+1)^2,\qquad \GG=\{0,\ldots,G_0\}^{10}.
\]
Use distinct labels for the origin $o$ in the full coordinate space, the graph points $z_\xi$ for $\xi\in\GG$, and the target $z$. The first two types of label are the small points. All coordinates of the small points have absolute value at most $4(G_0+1)^{111}$. In particular, the grid and its rule are fixed before choosing either auxiliary prime.

\hd{The target.}
For a prime $q\le2J^{10}$ with $q\nmid f(N)$ put
\[
 \begin{aligned}
 l&=\lceil H/(h\log q)\rceil+1,&
 e_j&=\lceil\log_q B_j\rceil\quad(j>1),\\
 e_1&=3hl-\sum_{j>1}j e_j,& e_U&=\sum_j(j-1)e_j .
 \end{aligned}
\]
As $\sum j\le35<3h$ and $\log f(N)<3H$, we have $e_1\log q\ge\log B_1$. Also
$\log U\le e_U\log q\le\log U+35\log q$. Divide $q^{e_U+l}$ by $U$, writing
$q^{e_U+l}=Ut_V+t_T$ with $0\le t_T<U$. Set
\begin{equation}\label{target}
 \begin{gathered}
 Y=N/q^{hl},\quad S=q^{-l},\quad X_j=B_j/q^{e_j},\\
 T=t_T/q^{e_U},\qquad V=t_V/q^l,\qquad r=v=0,\qquad w=U/q^{e_U}.
 \end{gathered}
\end{equation}
Then $Q(X)=f(N)q^{-3hl}$ and $ST+wV=1$. This proves \eqref{graphdef} at the target. The two extra variables $T,V$ will remove a power of $S$ from the polynomial expansion.

\secnew{The single-rule length comparison}\label{comparison}
We state the precise comparison used in the proof, in the notation of project 11 of Alp\"oge, an anonymous collaborator and Claude \cite{AAC}. The scalar estimates for the fixed scales appear in Sections~\ref{box}--\ref{last}. The form needed here has one distinguished factor and one rule. In particular, one need not transfer a sequence of elimination steps.

\hd{Admissibility.}
Use the unreduced numerators and denominators $y_i/q^{a_i}$ in \eqref{target}, with denominator 1 for zeros and for small points. The required bounds in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/AbcPolynomialMethod/AllDegreesAbc/DerivativeConstant.lean\#L12-L23}{DerivativeConstant} are
\[
  a_i\log q\le(\tau_i-1/K)J,\qquad
  R^{12}(\log\max(1,|y_i|)-a_i\log q)\le J .
\]
For $Y,S$ the denominator logs are bounded by $H+110\log q$ and $(H+110\log q)/h$. For all remaining entries use $3H+330\log q$. All target values have modulus at most 1 except possibly $V\le q^{35}$. At $H=2^{\nlim}$,
$\log q\le 11(\nlim+3)$, and $(\log 2+10\log(7H))/H$ decreases thereafter. Thus $330R^{12}\log q<10^{-9}H$ throughout. The size bound on the small points also suffices. The distinguished numerator $U$ is positive, prime to $q$ and satisfies $2\log U\le6H<(1-1/K)J$.

\hd{Orders and degrees.}
For a prime $p\nmid q f(N)$, specialize each rational coordinate in the ring of Witt vectors of its indicated length, using any lift modulo $p^2$. Work over $\F$. For length two the two variable weights are $1/p,1$, and for length one the weight is 1. Write $\deg$ for this degree and $\deg_\tau$ for the degree with each weight multiplied by its $\tau_i$. Write $\ord_{x,T}$ for the least degree after translating by $x$ using Witt addition and counting only the variables in $T$, assigning the others weight zero. The zero polynomial has infinite order. The set of all thirteen coordinates is $I$.

Write $t(x,T,c)$ for a vanishing condition at $x$ with order $>cL$, and $c(\tau,\gamma)$ for the condition $\deg_\tau<\gamma L$. We use the dual convention of \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/AbcPolynomialMethod/SubspaceAuxiliaryPolynomial/RulesDep.lean\#L15-L78}{RulesDep} and \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/NumberFieldHouses/IdealNormBounds/ConstantSizeC.lean\#L33-L46}{ConstantSizeC}, in which a join of expressions gives an intersection of polynomial spaces and a meet gives a sum. Define
\[
 \begin{aligned}
 S_a&=t(z,I,a), & T_\theta&=t(z,\{w\},\theta),\\
 P_1&=\bigvee_{\xi\in\GG}t(z_\xi,I,c_1),&
 P_0&=t(o,\{r,v\},c_0),\\
 P&=P_1\wedge P_0,&
 \KK&=c(\tau,\gamma)\vee\big(P\wedge t(o,\{w\},g_*+\theta)\big).
 \end{aligned}
\]
The rule threshold is $\theta$. The source in the relative length uses $a$.

\clearpage
\hd{Comparison used in Theorem~\ref{main}.}
We use the following fixed-scale form of \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/AbcPolynomialMethod/TowerConstants/DepthCondition.lean\#L37-L51}{DepthCondition}. Take any $N$ above the height cutoff, $J=7H$, and any decomposition $f(N)=\prod_j B_j^j$ of the type in Section~\ref{blocks}. Only the admissibility bounds above are needed here, independently of the lower bound on $d_w$ in \eqref{mass}. There is a prime $q\le 2J^{10}$ avoiding $f(N)$. For the resulting point \eqref{target} there are a prime $p>K$, $p\nmid q f(N)$, and a real $L\ge K$ with $L^3\le p$. For each lift of the points there is a nonnegative relative length $\len$ with
\begin{equation}\label{ineq}
 \begin{split}
 (d_wg_*-\gamma-2e)\len(S_a,\KK)
 &\le d_wg_*\big(\len(S_a,P)+\len(S_a,T_\theta)\big)+1/K,\\
 \len(S_a,P)&\le\len(S_a,P_1)+\len(S_a,P_0).
 \end{split}
\end{equation}
The two tests on this length are as follows.
\begin{enumerate}
\item For $\mathcal B=\bigvee_j t(x_j,T,c)$ with $T\ne\varnothing$, suppose that every polynomial of degree $<(1+3e)L$ having $\ord_{x_j,T}>(c-a-2e)L$ for all $j$ vanishes at $z$. Then $\len(S_a,\mathcal B)\le1/K$.
\item Suppose $A(z)\ne0$ and for every $G$ of degree $<3eL$, $AG$ has degree $<L$ and lies in
\begin{equation}\label{space}
 \begin{split}
 \{\deg_\tau<\gamma L\}\cap\Big(&
      \bigcap_{\xi\in\GG}\{\ord_{z_\xi,I}>c_1 L\}
       +\{\ord_{o,\{r,v\}}>c_0 L\}\\[-2pt]
       &+\{\ord_{o,\{w\}}>(g_*+\theta)L\}\Big).
 \end{split}
\end{equation}
Then $\len(S_a,\KK)\ge1$. Each space in the sum is cut off at degree $<L$.
\end{enumerate}
The two tests come from \code{PrimesSubNormFinrankData}. The inequality uses the case of a single factor in \code{RulesSumCondition\_3}. The arithmetic input is that these conditions hold together at the specified scale.

\hd{The three upper bounds.}
For $P_0$ and $T_\theta$ the order threshold in the first test is $eL>0$. In the first case the target has $r=v=0$, and in the second case it coincides with the test point. Setting the indicated increments equal to zero gives the required vanishing in each case.

For $P_1$ apply the all-degrees interpolation bound in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/AbcPolynomialMethod/IntegerPointAtomBounds/CardCondition.lean\#L14-L25}{CardCondition} and \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/AbcPolynomialMethod/IntegerPointAtomBounds/FactorialBoundPowLePowRight.lean}{FactorialBoundPowLePowRight}. For a graph on ten integral parameters of degree at most 111 and output depths at most two, it propagates order $>\eta$ on the grid to order $>0$ at every integral parameter when $111D\le M_0\eta$, the degree is $<D$, and $p>(2\cdot2\cdot10 M_0+1)^2$. Here $D=(1+3e)L$ and $\eta=25eL=(c_1-a-2e)L$. Both inequalities hold by the definition of $M_0$ and $p>K>G_0$. Lift the ten free parameters of \eqref{target} to integers modulo $p^2$. Evaluation on the integral graph gives exactly the target in every Witt coordinate. Thus
\begin{equation}\label{up}
                  \len(S_a,P)\le 2/K,\qquad \len(S_a,T_\theta)\le1/K.
\end{equation}

\secnew{A simultaneous count of three orders}\label{orders}
It remains to construct the polynomial for the lower test. Put $z_*=N\bmod p$ in Lemma~\ref{detlemma}. This is allowed because $p\nmid f(N)$. In polynomial formulas on the graph's ambient space let $(z',u')=Y/S^h$ in length two. In coordinates,
\[
 z'=\frac{Y_0}{S_0^h},\qquad
 u'=\frac{Y_1S_0^p-hY_0^pS_1}{S_0^{(h+1)p}},\qquad
 F=S_0^{pB_0}P_*(z',u').
\]
For a monomial of normalized degree $\nu$ and $u$-degree $i$, the denominator costs at most $p(h\nu+i)$ powers of $S_0$. Since $h(\mu+b_0/p)+b_0<B_0$, $F$ is a polynomial. Under the weights $\tau$, the quotient coordinates have weighted degree zero as homogeneous fractions, since $\tau_Y=h\tau_S$. Under ordinary normalized degree their degrees are nonpositive. Thus
\begin{equation}\label{Fcost}
       \deg F\le B_0,\quad \deg_\tau F\le B_0\tau_S,\quad
                    F(z)=S_0(z)^{pB_0}\ne0.
\end{equation}

For a polynomial $B$ let
\[
 o_1(B)=\min_{\xi\in\GG}\ord_{z_\xi,I}B,\quad
 o_0(B)=\ord_{o,\{r,v\}}B,\quad o_w(B)=\ord_{o,\{w\}}B.
\]
All three orders are superadditive under multiplication. We will construct an expansion in which every summand has large $o_1+o_0+o_w$. Different summands may use different orders.

\hd{Relations on the grid.}
Let $\Delta=\rho-r$ be the Witt difference in the ambient space. Put
\[
 d'=D(X_0)^p-w,\quad n'=S_0^pT+wV-1,\quad v'=n'-v .
\]
Here $X_0$ denotes the tuple $(X_{j,0})_{j\in\JJ}$. At every graph point the orders in all variables of $\Delta_0,\Delta_1,d',v'$ are at least $1/p,1,1,1$, respectively. For $d',v'$ this follows from the prime-field coordinates of the nodes and the $p$th powers on the two-layer inputs. For $\Delta$, translate the inputs by Witt increments. The constant Witt vector is zero. Each nonconstant Witt monomial contains an increment, so its second component contains either a first-index increment or the $p$th power of a zero-index increment. The addition carries have ordinary degree $p$ in the zero-index components. This gives the asserted second-component bound.

Write $\Phi(x,y)=(x^p+y^p-(x+y)^p)/p$ before reduction. In
\[
 \rho_0=r_0+\Delta_0,\qquad
 \rho_1=r_1+\Delta_1+\Phi(r_0,\Delta_0),\qquad
 D(X_0)^p=w+d',\qquad n'=v+v',
\]
every term on the right has sum of orders at least $1/p,1,1,1$, respectively, after expanding the carry. The corresponding degree bounds are $111/p,111,\deg D,2$. Only the two components of $r$ and the single component of $v$ are charged to $o_0$.

\clearpage
\hd{The denominator cost.}
Set
\[
 C_0=3(h+1)(b_0+d)=229488,\qquad j_0=C_0-B_0 .
\]
Substitute $(z',u')$ into \eqref{decomp}. Denote the Witt components of $Q(X)$ by $Q_0,Q_1$. The two factors now read
\[
 \begin{aligned}
 A_0&=(Q_0^p+\rho_0^p)/S_0^{3hp},\\
 A_1&=\frac{S_0^p(Q_1+\rho_1+\Phi(Q_0,\rho_0))
                  -3h S_1(Q_0^p+\rho_0^p)}{S_0^{(3h+1)p}} .
 \end{aligned}
\]
Indeed $f(Y/S^h)=(Q+\rho)/S^{3h}$ as a Witt vector. Allow $3b_0(h+1)$ units of $p$ powers of $S_0$ to clear each multiplier, and $3h+1$ units per remaining factor. Thus $S_0^{pj_0}F$ has a polynomial expansion of degree at most $C_0$ term by term. The same bounds hold after the preceding substitutions, since $3h=165>111$ and $\sum j\le35$.

\hd{Counting the carry only once.}
Both $Q_0^p$ and $Q_1$ are divisible by $D(X_0)^p$. For the second component this follows from
\[
 Q_1=\sum_{j\in\JJ} j X_{j,1} X_{j,0}^{p(j-1)}
                             \prod_{i\ne j}X_{i,0}^{pi}.
\]
In each of the $d$ factors, a choice of $\rho_1$ or $\rho_0^p$ contributes at least 1 to the sum of orders. Suppose there are $m_0$ other factors, and let $j$ be the sum of the indices $i$ in their carry terms $Q_0^{p-i}\rho_0^i$. The product of those $m_0$ factors contains
\[
                     \rho_0^j D(X_0)^{pm_0-j}.
\]
Use complete $p$th powers in the second factor, leaving the remainder untouched. The sum of orders is at least
\[
               \frac jp+\left\lfloor m_0-\frac jp\right\rfloor
               \ge m_0-1 .
\]
Thus the total is at least $g=d-1=499$, independently of the number of carry terms.

\hd{Removing the extra denominator.}
Multiply $F$ by $1=(S_0^pT+wV-n')^{j_0+g-1}$. Terms with at least $j_0$ copies of $S_0^pT$ use the expansion of $S_0^{pj_0}F$ above. Every other term has at least $g$ copies of $wV$ or $n'$ in total. The first class has degree at most $C_0+j_0+2(g-1)$ and the second at most $B_0+2(j_0+g-1)$. Consequently
\begin{equation}\label{split}
 F=\sum_\ell F_\ell,\qquad o_1(F_\ell)+o_0(F_\ell)+o_w(F_\ell)\ge499,
       \qquad \deg F_\ell\le2C_0-B_0+2g=411454.
\end{equation}

\secnew{The lower bound and the contradiction}\label{finish}
\begin{prop}\label{lower}
For the length in Section~\ref{comparison}, $\len(S_a,\KK)\ge1$.
\end{prop}
\begin{proof}
Take $j=\lfloor\alpha L\rfloor$ and $A=F^j$. This polynomial is nonzero at the target. For $\deg G<3eL$, equation \eqref{Fcost} gives
\[
       \deg_\tau(AG)<(B_0\tau_S\alpha+3e)L=\gamma L.
\]
Expand $F^j$ using \eqref{split} and multiply each term by $G$. The degree of each resulting term is less than $L$, since
\[
                   411454/412000+3\cdot2^{-22}<1 .
\]
For each term the sum of the three orders is at least
\[
 gj>g\alpha L-g>(g\alpha-e)L
          =(c_1+c_0+g_*+\theta)L ,
\]
where $eL\ge eK>g$. Hence at least one of the three strict thresholds in the sum of spaces in \eqref{space} is attained by that term. Adding the terms puts $AG$ in the sum. The weighted degree restriction holds for $AG$ itself by the first display. This distinction permits the larger ordinary degree in \eqref{split}. The lower test now gives the result.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
The choice of the six blocks gave \eqref{mass}. With the constants of Section~\ref{graph},
\[
 \frac{1.79963}{7}\left(\frac{499}{412000}-43e\right)
   -\frac{48520\cdot 1.00001}{7\cdot55\cdot412000}-5e
       > 6e .
\]
In fact the left side divided by $e$ exceeds $6.95$. Thus
$d_w g_*-\gamma-2e>6e$ and $0<d_w g_*<1$.
Using Proposition~\ref{lower}, \eqref{ineq} and \eqref{up} in this order, we obtain
\[
 6e < (d_wg_*-\gamma-2e)\len(S_a,\KK)
       \le d_wg_*\frac3K+\frac1K <\frac4K .
\]
This contradicts $6\cdot 2^{-22}>4\cdot 2^{-600}$.
\end{proof}

\hd{What sets the height threshold.}
All polynomial calculations above use only $p>K$, $L\ge K$ and the stated comparison. The remaining question for the constants is the scale at which that comparison is applied. We give the estimates below, separating the local volume, the residue approximation and the final conversion of the error into a relative length. This also locates the dependence on the arithmetic estimates of \cite{AAC}.

\secnew{Local volume and the size of the rule}\label{box}
We now detail the parameter changes for Section~\ref{comparison}. Linked names refer to source files at the revision of \cite{AAC} listed in the references. We use the intermediate estimates before their parameters are combined into a uniform constant.

\hd{Two local scales.}
Let $B=22$ be the number of components. Write $\sigma$ for the geometric scale. Choose
\begin{equation}\label{scl}
 \begin{gathered}
 A=8,\quad N_s=\frac1{8BA}=\frac1{1408},\quad
 d_\Box=\frac{eN_s}{2B}=\frac{e}{16B^2 A},\\
 N_{\rm loc}=N_s\sigma,\qquad \Delta_{\rm box}=d_\Box\sigma,\qquad
 L=(1-e)N_{\rm loc},\\
 F_*=8\cdot 2^{809+9}(8/d_\Box^2)^B,\qquad m=(K+1)5BF_* .
 \end{gathered}
\end{equation}
In \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/AbcPolynomialMethod/GeneralPosition/IhAtom.lean\#L147-L158}{IhAtom} the scale $s.N$ is defined by $s.\eps/s.A$. Here we keep $s.A=A$, $s.\eps=e/(2B)$ and $s.N=N_s$ as three separate parameters on both sides of the comparison. To see the effect, the atom thresholds of \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/AbcPolynomialMethod/GeneralPosition/TightDep.lean\#L14-L31}{TightDep} are
\[
                A,\quad \gamma N_s,\quad c_T A-\theta N_s,\quad A+d_\Box .
\]
Multiplying by $\sigma$ gives the four geometric thresholds, including $A\sigma+\Delta_{\rm box}$ for the last. This is the substitution in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/AbcPolynomialMethod/GeneralPosition/DepDepIdentity.lean\#L142-L171}{DepDepIdentity}. The factor translation in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/GaussianGeometryEstimates/LevelPackages/RuleUnfold.lean\#L52-L93}{RuleUnfold} and \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/GaussianGeometryEstimates/LevelPackages/DistConditionInr.lean\#L64-L115}{DistConditionInr} combines $\theta N_s$ and $g_*N_s$ into $(\theta+g_*)N_s$. For the size and normalization steps of \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/GaussianGeometryEstimates/LevelPackages/SubmoduleEqAevalDistinct.lean\#L73-L116}{SubmoduleEqAevalDistinct} and \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/AbcPolynomialMethod/AtomRules/RelativeInequalityAt.lean\#L59-L67}{RelativeInequalityAt} we have $d_\Box\le1$, $A\le m$, $1/m\le N_s\le1$.

For $\sigma\ge m$ write $\Delta=\Delta_{\rm box}$ in the next two displays. The conditions on the box in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/AbcPolynomialMethod/GradedOperatorSlices/ArithmeticCondition.lean\#L39-L50}{ArithmeticCondition} follow directly from \eqref{scl}.
\[
 \begin{gathered}
 80B\le\Delta,\qquad 8\Delta\le N_{\rm loc},\qquad
 2B\Delta=e N_{\rm loc},\qquad 24N_{\rm loc}\le\sigma,\\
 3\sigma\le A\sigma,\qquad 8B(A\sigma)N_{\rm loc}=\sigma^2,\qquad
 2000B\le\sigma,\qquad B(\sigma^2+\Delta+2)<\sigma^3.
 \end{gathered}
\]
In particular $\sigma\ge320B^3 A/e^2$. These inequalities also give the degree cutoff in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/AbcPolynomialMethod/GradedOperatorSlices/ScaleLen2.lean\#L34-L82}{ScaleLen2} and the error estimate in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/AbcPolynomialMethod/GradedOperatorSlices/HdistLog.lean\#L103-L130}{HdistLog}.

\hd{Gaussian mass.}
There are thirteen coordinates of variance $\sigma^2$ and nine of variance $2\sigma^2$. Since $192\Delta\le\sigma$ and $\Delta\ge80$, the lower bound in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/AbcPolynomialMethod/GradedOperatorSlices/ScaleDep.lean}{ScaleDep} for a coordinate of variance $i\sigma^2$ is $\exp(-A^2/(2i))d_\Box^2/(8i)$. The unshifted mass is at least
\[
          V_0=\frac{\exp(-560)}{2^9}\left(\frac{d_\Box^2}{8}\right)^{22},
         \qquad 560=13\cdot32+9\cdot16 .
\]
The ratio under translation is at most $\exp(1/(2B))$ per coordinate by $8B(A\sigma)N_{\rm loc}\le i\sigma^2$. The product costs at most $\exp(1/2)$.

\clearpage
\hd{Tail estimate.}
In the two levels $j=0,1$ of \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/AbcPolynomialMethod/GradedOperatorSlices/ScaleLen.lean\#L296-L345}{ScaleLen} one has $x_1\le A\sigma$ and $0\le x_2\le2\Delta_{\rm box}+6$. Thus
\[
        x_1+\frac{jx_1+x_2}{j+1}
               \le \tfrac32 A\sigma+\Delta_{\rm box}+3 .
\]
For $j=0$ use $\Delta_{\rm box}+3\le A\sigma/2$, and for $j=1$ substitute directly. The distance from the tail after rounding $N_{\rm loc}$ up is at least
\[
    (A/2-3d_\Box-N_s-19/\sigma)\sigma>3.99\sigma .
\]
Each of the 22 tail bounds in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/AbcPolynomialMethod/GradedOperatorSlices/BoxBlock.lean}{BoxBlock} uses variance at most $2\sigma^2$. Their sum, relative to the original mass and allowing for the translation, is at most
\[
                        22\exp(1/2-3.99^2/4)<3/4 .
\]
It suffices to retain a quarter of the mass. Since $560<809\log 2$, we have $F_*V_0/4\ge2$. The discarded lengths in the two tests are controlled by
\[
    \frac{5B(K+1)F_*}{\sigma}\le1,\qquad
    \frac{5BF_*}{\sigma}\le\frac1K .
\]
Thus the lower test retains at least $2-1=1$. In the length conversion of \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/AbcPolynomialMethod/GradedOperatorSlices/HzeroDepDepHcont.lean}{HzeroDepDepHcont} and \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/ResidueGeometry/ResidueBoundAssembly/ArithmeticCurveHeights.lean}{ArithmeticCurveHeights} the remaining requirements are $K\le(1-e)N_s m$ and $KF_*\le(1-e)m$. Both follow from \eqref{scl}. In particular $K\le L\le\sigma$.

\hd{Counting just the expressions used.}
In Section~\ref{comparison} the numbers of leaves of $P$ and $\KK$ are $|\GG|+1$ and $|\GG|+3$. Scaling in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/AbcPolynomialMethod/TowerConstants/Rules.lean\#L13-L23}{Rules} preserves these numbers. Each leaf gives at most $5B+2$ leaves after expansion. The list in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/AbcPolynomialMethod/TowerConstants/SubmoduleRelativeInequalityAt.lean\#L327-L331}{SubmoduleRelativeInequalityAt} consists of $S_a$, $S_a\wedge\KK$, $S_a\wedge P$ and $S_a\wedge T_\theta$. Consequently the combined size and each of the pairwise sizes needed in the comparison are bounded by
\begin{equation}\label{tree}
          W=(5B+2)(2|\GG|+13)\le K,\qquad |\GG|=(G_0+1)^{10}<2^{590}.
\end{equation}
The actual weight bounds are $2/K\le\tau_i\le1$, $0<g_*<1$, $\gamma+e<1$ and $a,c_0,c_1,\theta\ge2e$. The scale $R$ controls the arithmetic error while $m$ controls the local volume. The inequalities linking them are
\begin{equation}\label{budget}
        K\le R,\qquad 0.57R^8\ge m,\qquad
                 (13/N_s+6)\,W\,256m\le R^4 .
\end{equation}
For example $W<2^{598}$ and $m<2^{3163}$, so the last product is less than $2^{3784}$, whereas $R^4=2^{3840}$. Section~\ref{last} derives the factor $256/R^4$ and the multiplier $13/N_s+6$.

\secnew{Residue approximation at the chosen height}\label{residue}
Write $b=190$, $C=6b+1=1141$, $t=J^{1/C}$, $x=\log t$ and $Z=2\log J+4$. The numerical cutoff comes from the distance estimate in Section~\ref{levels}. We need $t^3\ge512R^{86}$. Since $J=7H$ and $R=2^{960}$, it suffices to have
\begin{equation}\label{numeric}
 \log_2 H\ge C(3+960\cdot86/3)=\nlim .
\end{equation}
Then $x\ge18000$ and
\[
 Z\le2300x\le t^{1/1000},\qquad
       2\cdot10^{144}Z^{72}\le t,\qquad 5Z^2\le\sqrt t .
\]
For the middle bound compare $x^{1000}/1000!$ with $2\cdot10^{144}(2300x)^{72}$ at $18000$ and use monotonicity of their ratio. Throughout \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/ResidueGeometry/ResidueBoundAssembly/SizesResPrimes.lean}{SizesResPrimes} take
\[
                 t^{190}/2\le\lambda\le t^{190},\qquad
                 \lambda\ge t^{189},\qquad \lambda^6\le J .
\]
The uniform packaging in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/ResidueGeometry/ScaleRegimes/SitesLam2.lean\#L13-L37}{SitesLam2} requires an exponent of at least 530. To obtain the exponent six here we use the estimates for addition, projection and interval extension before that packaging. Let $c_*\le2000$ denote the number field constant. We use the centred rational approximations of \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/GaussianGeometryEstimates/BoundedFiltrationIntegrals/IsRat.lean\#L104-L131}{IsRat}, with range measuring the size of the support and height measuring the cost of the approximation. Exceptional fractions refer to the finite prime interval in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/ResidueGeometry/ScaleRegimes/SumLeData.lean\#L25-L45}{SumLeData}.

\hd{Addition.}
Set $S_0'=4\lambda^{9/8}$ and $\epsilon_0=\lambda^{-6}$. For two inputs of ranges $R_i\le S_0'-2\epsilon_0$ and heights $B_i\le3J^2$, retain the logarithm in the box estimate of \code{distBound\_31}. The height in addition to $B_1+B_2$ is at most
\[
                 c_* S_0'\log(2S_0'/\epsilon_0)<\lambda^{6/5}.
\]
Indeed the logarithm is at most $8\log\lambda\le8t$. Round the inputs within $2\epsilon_0$, add, and subtract the first moment, of absolute value at most $4\epsilon_0$. The output range is at most $R_1+R_2+8\epsilon_0$ and the real distance error at most $8\epsilon_0$.

For a prime $P$ the reduction error before centring satisfies $d_P^2\le8S_0' f_P$ with $f_P\ge0$ and $\sum_P f_P\log P\le B_1+B_2+\lambda^{6/5}$. Using at least $J^9/2$ primes as in \code{powBoundInProof\_30}, the fraction with $d_P>\epsilon_0$ is at most
\[
        16S_0'(6J^2+\lambda^{6/5})\lambda^{12}/J^9\le\lambda^{-20}.
\]
Here $9/8+12-7\cdot6<-20$. Since reduction is nonexpanding, rounding and centring bring the good-prime error to at most $9\epsilon_0$. We allow $10\epsilon_0$ at both types of place.

\clearpage
\hd{Two projection accuracies.}
Use the finite group sampling of \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/ResidueGeometry/ResidueFamilies/BLeIsRat2.lean}{BLeIsRat2} and the stabilizer approximation of \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/ResidueGeometry/ResidueFamilies/IncLam.lean\#L139-L184}{IncLam}. For an input of height at most $B'\le2J^2$ and range at most $R'$, we need the following estimates for the extra distance and the fraction discarded.
\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
Use & Range $R'$ & Distance & Exceptional fraction\\
\midrule
Small interval & $\lambda^{9/8}$ & $1/100$ & $1/(100\lambda)$\\
Extension & $32t$ & $1/(100\lambda)$ & $1/(100\lambda)$\\
\bottomrule
\end{tabular}
\end{center}
Put $P_0=\lceil\lambda^{7/2}\rceil$ and $\xi=10^{-6}/\lambda$. At each place the expected squared error of the sample is at most $(R')^2/P_0$. The choice argument in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/ResidueGeometry/ScaleRegimes/GoodLam.lean}{GoodLam} gives one sample with real squared error at most $3(R')^2/P_0$ and prime squared error at most $3(R')^2/(P_0\xi)$ outside a fraction $\xi$. Indeed each of the two failure probabilities is at most $1/3$ by averaging. The latter error bound is at most
\[
 \begin{cases}
  3\cdot10^6\lambda^{-1/4}<10^{-10},& R'\le\lambda^{9/8},\\
  3\cdot10^6(32t)^2\lambda^{-5/2}<10^{-10}\lambda^{-2},& R'\le32t .
 \end{cases}
\]

Retain the order and parentheses of \code{spanToList}. Store each partial sum divided by its length. With samples $y_i$ and the previous approximation $\widehat m_{i-1}$, approximate
\[
       \left(\frac{i-1}{i}\widehat m_{i-1}\right)
                     \boxplus_2\left(\frac1i y_i\right).
\]
By joint positive homogeneity the exact version gives the ordered sum divided by $i$. This argument uses no associativity. Positive scaling multiplies range and height by the same scalar. Applying the addition estimate and the distance inequality inductively gives range $\le R'+10i\epsilon_0$, height $\le B'+i\lambda^{6/5}$ and extra error $\le10i\epsilon_0$ at both places outside an additional fraction $i\lambda^{-20}$. These bounds stay within the input limits for addition, since
\begin{equation}\label{sample}
 10P_0\epsilon_0\le\xi,\qquad P_0\lambda^{-20}\le\xi,\qquad
                  P_0\lambda^{6/5}\le\lambda^{24/5}.
\end{equation}

Use distance $\xi$ for the finite stabilizer approximation, simultaneously over the finitely many primes. Projection is nonexpanding at each place, so the bounds in the table follow by adding the errors, retaining the original input distance at prime places. The output range increases by at most 1 and the height by at most $\lambda^{24/5}$. Applying the same construction to a constant random variable, with real projection zero, gives the radius estimate used in \code{isRelPrimeBind}.

\secnew{The two interval constructions}\label{interval}
For the windows in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/ResidueGeometry/ResidueApproximation/NameIsRat.lean\#L20-L31}{NameIsRat} put
\[
 \begin{gathered}
 \delta=(100Z^2t^5)^{-1},\quad \rho=16\delta^{-2},\quad
 \Theta=4096\delta^{-2},\quad \epsilon=\frac{\delta^{12}}{10^{24}t},
       \quad \omega=\sqrt{t\epsilon},\\
 \eta=t^{-2},\qquad \eta'=\eta+2/\rho .
 \end{gathered}
\]
This use of $\rho$ is local to the interval construction. We have $t^{-6}\le\delta$, $100\delta\le1$, $\lambda\delta\ge100$, $\rho\ge8t^2$ and $2(\eta'-\eta)=\delta^2/4$. Thus the twice-counted difference in window masses in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/ResidueGeometry/DenseGeometryEstimates/OrderPowBound.lean\#L121-L138}{OrderPowBound} is at most $\delta^2/4$ and twice the larger mass is at most 1. The count in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/ResidueGeometry/ResidueApproximation/HbaseOrder.lean\#L49-L68}{HbaseOrder} and the final rounding use
\begin{equation}\label{iter}
 \frac{t^6}{\epsilon^3}=10^{144}Z^{72}t^{189}\le\lambda,\qquad
         \Theta^2\omega=\frac{4096^2\delta^2}{10^{12}}<\frac{\delta^2}{10000}.
\end{equation}
In particular the iteration count $k$ in \code{cardBound\_18} satisfies $10k+7\le\epsilon\lambda/t$.

\hd{Reduction and initialization.}
For the truncation of \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/GaussianGeometryEstimates/BoundedFiltrationIntegrals/DistBound2.lean\#L33-L58}{DistBound2} it suffices that $\lambda^{4c}\le\exp(t)$ for $c\le10$, since $40\log\lambda\le7600x\le\exp x$. Keep the entropy and negative-coordinate approximations with range $t^2$, height $\lambda$, accuracy $\lambda^{-2}$. In the good-reduction bound of \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/ResidueGeometry/ScaleRegimes/SumLeData.lean\#L25-L45}{SumLeData}, write $r_E$ for the sum of ranges and $E.H$ for the height parameter there. The calls use $r_E,\log(2 E.H r_E)\le\lambda^5$ and total input height at most $J^4$. The log-weighted error is bounded by
\[
               2r_E(J^4+c_*\lambda^{15})\le J^5 .
\]
The local squared error is at most $8r_E$ times the local error weight. Thus at accuracy $\lambda^{-5}$ the exceptional fraction is at most $16\lambda^{15}J^{-4}\le\lambda^{-5}$. This applies in the initial iteration, in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/ResidueGeometry/ResidueBoundAssembly/HaveILeRfl.lean}{HaveILeRfl}, and in the three-point step below.

The two large-power comparisons in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/ResidueGeometry/ResidueApproximation/ArithmeticLeRfl2.lean\#L182-L218}{ArithmeticLeRfl2} only need $108\lambda^3\le J$ and $22\lambda^8\le J^9$, respectively. Both follow from $\lambda^6\le J$. The other size comparisons use $2\lambda\le J$. This keeps the height increment $\lambda^4$ per step and the resulting height bound $\lambda^5$ in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/ResidueGeometry/ResidueApproximation/ArithmeticLeRfl.lean\#L115-L131}{ArithmeticLeRfl}.

\hd{Ranges for two successors.}
Let $D_*=\lambda^{11/2}$ and use bounds $R_P=6P\lambda t^2$, $B_P=3P D_*$ for $P=1,\Theta,\Theta^2$. At the two successor steps in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/ResidueGeometry/ScaleRegimes/LamBound.lean\#L120-L135}{LamBound} we have
\[
       100\rho\Theta\lambda t^2\le100\Theta^2\lambda t^2\le\lambda^{9/8},
                    \qquad 100\Theta^2D_*\le J .
\]
Indeed $\Theta=4096\cdot10^4 Z^4t^{10}$. The exponent of $t$ in $100\Theta^2t^2$ is at most $22+0.008+0.01<189/8$, absorbing the fixed constants.

\clearpage
\hd{Accounting for each successor.}
We give the input bounds for the first row of the projection table. All distances below are extra errors in the indicated operations.

\begin{enumerate}
\item In \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/ResidueGeometry/ScaleRegimes/MatrixDerivationCondition.lean\#L48-L86}{MatrixDerivationCondition} the entropy approximation multiplied by $\lambda$ has height $\le\lambda^2$ and error $\le1/\lambda$. One addition costs at most 2 in distance and $1/\lambda$ in exceptional fraction. Projection and the radius comparison of \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/ResidueGeometry/ResidueApproximation/ArithmeticLeRfl3.lean}{ArithmeticLeRfl3} cost at most $2/100$ more in distance. The fraction discarded is at most $3/\lambda$ in all. This fits the allowance $e'+\delta'+4$ for input errors $e',\delta'$ and costs at most $D_*$ in extra height.

\item In the three-point constructions of \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/ResidueGeometry/ResidueFamilies/ExistsArithmeticSubIff2.lean}{ExistsArithmeticSubIff2} and \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/ResidueGeometry/ResidueFamilies/ExistsSubIffIsRat3.lean}{ExistsSubIffIsRat3}, let $R'$ bound all three ranges. The integral step is at most $R'+3$. By \code{finLeSum\_2} in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/Framework/ArakelovDegreeBounds/BoundedStepFiltrations/InjectiveGtMatrix.lean\#L85-L94}{InjectiveGtMatrix}, the extra height is at most
\[
             (6+6c_*)[3(R'+3)]^3\le\lambda^4 .
\]
The negative-coordinate approximation multiplied by at most $2\lambda$ and one addition fit the distance allowance 15. At primes use the good-reduction estimate above. The three inputs have no pole at the evaluation point for the primes $>7$ used here.

\item In \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/ResidueGeometry/ResidueApproximation/AccAdm.lean\#L54-L77}{AccAdm} two projections and a radius comparison fit the increase from 15 to 20. Together with the bad primes of the three-point step they cost less than $1/(2\lambda)$ in exceptional fraction. The initial addition costs at most $\lambda^{-20}$ more. This preserves the increment $1/\lambda$ and the bounds $7e',19e',12e'$ for $e'\ge30$. With both input heights $\le D$ the first addition gives $2D+\lambda^{6/5}$. Charge this three times, then add
$\lambda^4+2\lambda^2+\lambda^{6/5}+2\lambda^{24/5}$. The result is at most $6D+2D_*$.

\item For \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/ResidueGeometry/ResidueApproximation/PowZeroOneMul.lean\#L43-L55}{PowZeroOneMul} start at $2\lambda^5+D_*\le3D_*$. For $P=1,\Theta$ the two bounds propagate because $\Theta=256\rho$ and
\[
 \begin{aligned}
  \rho(6B_P+2D_*)+D_*&\le 3P\Theta D_* ,\\
  \rho(6R_P+4\lambda t^2)+\lambda t^2+2&\le 6P\Theta\lambda t^2 .
 \end{aligned}
\]
The remaining comparisons use $202\rho\le\Theta$, $40\rho P t^2\le\lambda$ and $\Theta^2\le\lambda$.
\end{enumerate}

\hd{Rounding.}
In \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/ResidueGeometry/ResidueApproximation/AdmRound.lean}{AdmRound} write $X_j=\Theta^j\omega$, $0\le j\le2$. By \eqref{iter}, $\Theta^j\epsilon\le X_j\le\delta^2/10000$. The squared distance coefficient is at most $(1/4+21/10000)\delta^2<(3\delta/5)^2$. Also $18X_j+1/\lambda\le\delta$ and $X_j+3\delta/5+3/\lambda\le\delta$. The height here is divided by $\lambda$, leaving at most $3\Theta^2D_*/\lambda$. Thus \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/ResidueGeometry/ResidueBoundAssembly/NumSucc.lean\#L16-L58}{NumSucc} returns error $2\delta$ and extra height at most $\lambda^6$.

\clearpage
\hd{Extending the interval.}
For the rounding in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/ResidueGeometry/ResidueBoundAssembly/ArithmeticLeRfl.lean\#L30-L57}{ArithmeticLeRfl} take
\[
 \begin{gathered}
 k'=\lceil t^7\rceil+2,\qquad \lambda/2\le\ell\le\lambda,\qquad
 T'=2+\lceil t^7\rceil/2,\\
 r'=\lceil\ell(2t+3)+2\rceil\le4\lambda t,\qquad k'\le2t^7 .
 \end{gathered}
\]
Here $\ell$ is the lower window parameter of that construction. Use $\lambda^5$ for the height cost of addition. Its distance error is below $1/\lambda$ and hence at most 1 after multiplication by $\ell$.

In \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/ResidueGeometry/ResidueBoundAssembly/LogBoundRed.lean\#L99-L109}{LogBoundRed} retain the two estimates \code{logLePow\_8} and \code{logBound\_79} of \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/ResidueGeometry/ScaleRegimes/DataExtIff.lean\#L15-L35}{DataExtIff}. Put $L'=\lambda^{1.01}$. Since $k',r'\le L'$, the extra term before normalization is at most $(k'+1)4c_* (L')^6$. The division by $T'\ell$ in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/ResidueGeometry/ResidueBoundAssembly/LogBoundPlaceForm.lean\#L52-L69}{LogBoundPlaceForm} then gives
\begin{equation}\label{division}
       \frac{(k'+1)4c_*(L')^6}{T'\ell}
                      \le24c_*\lambda^{5.06}\le\lambda^{5.2}.
\end{equation}
The input height sum before normalization is at most $T'\ell(J^2+\lambda^5)\le J^4$, within the good-reduction budget. This leaves the main coefficient $1+3/\sqrt t$ unchanged.

By \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/ResidueGeometry/ScaleRegimes/LamIsRat.lean\#L35-L46}{LamIsRat} the normalized range is at most $k'(r'+2)/(T'\ell)\le32t$. In \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/ResidueGeometry/ScaleRegimes/AdjoinIdentity3.lean\#L32-L67}{AdjoinIdentity3} use the second row of the projection table. For input heights $D_i\le J^2/2$, window coefficient $\sigma_0\le\lambda$ and modulus $\log Q'\le2J$, the projection input has height
\[
             D_1+D_2+\sigma_0\log Q'+\lambda^5+\lambda^{5.2}\le2J^2 .
\]
Adding $\lambda^{24/5}$ for projection gives an extra cost at most $\lambda^{5.4}$. The discriminant term $\sigma_0 n(\log\Delta'+1)$ in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/ResidueGeometry/ResidueBoundAssembly/LeastSymDistinct.lean}{LeastSymDistinct} is at most $\lambda^2$, so the total increment fits $\lambda^6$. Here $n=2$ and $\log\Delta'$ denotes the local discriminant term in that estimate.

\hd{Returning to the prime interval.}
Write $u=2\delta$. The extension error of \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/ResidueGeometry/ResidueBoundAssembly/FibreWide.lean\#L21-L41}{FibreWide} is bounded by $4u$. After stage $i=0,1,2$ the error and extra height are at most
\[
                  (5Z^i-4)u,\qquad (2Z^i-1)\lambda^6 .
\]
Indeed each extension runs at most $Z-1$ times, and $u+(Z-1)5Z^iu\le(5Z^{i+1}-4)u$. The height recurrence follows from $1+(Z-1)2Z^i\le2Z^{i+1}-1$. During the iteration $4\lambda J+2Z^2\lambda^6\le J^2/2$. Thus the final errors required in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/AbcPolynomialMethod/MultiPrimeLifting/ResLog.lean}{ResLog} are bounded by $5Z^2u\le t^{-5}$ and $2Z^2\lambda^6\le t^{6b+1}=J$, respectively. This explains the choice $C=6b+1$ in \eqref{numeric}.

\secnew{Lifting the residue estimates}\label{levels}
The threshold in \eqref{numeric} now enters a second time, in the precision of the lift. We keep the two residue levels of \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/ResidueGeometry/ResidueBoundAssembly/SizesResPrimes.lean}{SizesResPrimes}. The logarithmic comparisons there use $C\ge810$ and $\log J\le t$. The previous section supplies $t^{-5}$ before passing to $2t^{-5}$ at the prime places.

\hd{Level sizes.}
Use the comparisons in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/AbcPolynomialMethod/MultiPrimeLifting/ScaleCondition.lean\#L81-L103}{ScaleCondition} directly, since the sufficient condition $t^{10(b+30)}\le J$ of \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/AbcPolynomialMethod/MultiPrimeLifting/SubringMembershipScale.lean\#L12-L18}{SubringMembershipScale} would exceed the available height. For the simultaneous lift the requisite inequalities are
\[
        8t^{2b+3}J+2t^{b+2}J+4t^{2b+14}\le J^2,\qquad
        8t^{b+5}J^{-2}\le1 .
\]
Both follow from $J=t^{1141}$. This also gives the bounds $t^{500},t^7,t^b\le J$ of \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/AbcPolynomialMethod/MultiPrimeLifting/RootAckLamCondition.lean}{RootAckLamCondition}, \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/AbcPolynomialMethod/MultiPrimeLifting/ExplicitBoundsCondition.lean}{ExplicitBoundsCondition} and \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/AbcPolynomialMethod/MultiPrimeLifting/ExplicitBoundsCondition2.lean}{ExplicitBoundsCondition2}. Thus the dimension and height limits in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/AbcPolynomialMethod/MultiPrimeLifting/CardRootAckLamSizesData.lean\#L81-L92}{CardRootAckLamSizesData} are $\lfloor J^{1/4}\rfloor$ and $J^3$, with $\Lambda=\lceil t^b\rceil$. In \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/GaussianGeometryEstimates/LevelPackages/NumFactorialBoundRootAckLevelData.lean\#L144-L158}{NumFactorialBoundRootAckLevelData} use the level data
\[
 \rho_{\rm lev}=\lfloor J^{1/5}\rfloor,\quad D_{\rm lev}=J^{3/2},\quad
 \rho_0=\lfloor t^{206}\rfloor,\quad k_0=R^{122},\quad D_{\rm base}=J^2.
\]
The size verifications in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/GaussianGeometryEstimates/LevelPackages/Level2.lean}{Level2} are
\[
 \begin{gathered}
 \Lambda t^{29}\le t^{220}\le J^{1/5},\qquad \Lambda\le\rho_{\rm lev},\\
 R^{60}\rho_{\rm lev}\le\lfloor J^{1/4}\rfloor,\qquad
 R^{60}\rho_{\rm lev}J^2\le J^3,\\
 k_0\le t^5,\qquad k_0\rho_0\le t^{211}\le J^{1/5},\qquad k_0D_{\rm lev}\le J^2 .
 \end{gathered}
\]
Indeed $R^{60}\le t^3<J^{1/20}$. For the trace and root estimates put $v=J^{1/20}$. Then $8R^{120}\le v^{35}$, $2R^{60}t^2 v^{10}\le t^5 v^{10}\le J$, and $R^{60}\le v^3$. The exponential and logarithmic terms are covered by
\[
 R^{60}\exp(22t-t^2)\le J^{-1},\qquad
 (t^2+11t)R^{60}\le t^6\le J,\qquad 2t^2 R^{12}\le J .
\]

\hd{Node translations.}
Put $Y'=k_0\rho_0$. The estimates of \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/GaussianGeometryEstimates/LevelPackages/Level.lean\#L189-L203}{Level} read $2k_0Y'\le J$ and
$186(Y')^2\log(2k_0Y')\le186t^{423}\le J$. In \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/GaussianGeometryEstimates/LevelPackages/Level4.lean}{Level4} the displacement bounds are $k_0\exp(-t^2)\le J^{-1}$ and
\[
           2+\sqrt{12\rho_0+8}\le7t^{103}\le\Lambda/R^{60},
\]
using $7R^{60}\le t^3$. For the finite index bound in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/LocalDegreesAtPrimes/PrimeWeightedDegrees/PowBound.lean\#L54-L58}{PowBound} one has $400R^{14}\le t^3$.

\clearpage
\hd{Separating two kinds of height bounds.}
For this and the next section write
\[
                 X=\Lambda^2J,\qquad D_i=\Lambda/R^i .
\]
The lift always needs distance error $\le D_{60}$. Its height needs higher precision only at the calls with small weights. To count the weights, take $z_0=R^{13}$. Each coordinate in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/GaussianGeometryEstimates/LevelPackages/PrimesSubmoduleMatrix.lean\#L19-L65}{PrimesSubmoduleMatrix} has at most $\lceil\tau_i z_0\rceil+1\le z_0+1$ active indices. For an index $i$ the weight sum is $i+o$ with level $o\in\{0,1\}$. Including a possible zero index, the contribution per coordinate is at most
\[
              \frac{(z_0+1)(z_0+2)}2+(z_0+1)+1\le2z_0^2.
\]
Hence for all three inputs in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/GaussianGeometryEstimates/LevelPackages/UnivEqInl.lean\#L176-L244}{UnivEqInl} we may use $s\le106R^{26}$ for the total weight and $53(z_0+3)\le R^{15}$ for the index count. We used the common upper bound 53 for the number of components, which is 22 here. The calls in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/GaussianGeometryEstimates/LevelPackages/ValuationConditionDvdFinrankBound.lean\#L42-L78}{ValuationConditionDvdFinrankBound} need only the coarse height and the integral level bounds. The calls of \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/GaussianGeometryEstimates/LevelPackages/IdealBoundLevel.lean\#L130-L173}{IdealBoundLevel} use the two columns of \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/AbcPolynomialMethod/GeneralPosition/TightDep.lean\#L14-L31}{TightDep}, each supported on one level with weight at most 1. These have $s\le106$.

For the distance in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/GaussianGeometryEstimates/LevelPackages/Level3.lean\#L90-L145}{Level3} we obtain
\begin{equation}\label{dist}
        \frac{4s}{t^3}+\frac{1+s}{t^4}
             \le\frac{425R^{26}}{t^3}\le R^{-60}.
\end{equation}
This is the use of $t^3\ge512R^{86}$. Multiplication by $\Lambda$ gives $D_{60}$. For height, the main term $\HH$ of \code{logHeightFinrank\_2} satisfies $\HH\le(8/5)sX$, using depth two and $\kappa\le 2\Lambda^2/5$. The lifted height is at most
\[
                     (1+3/\sqrt t)\HH+X/t^{13}.
\]
For large weights this is at most $400R^{26}X\le t^{29}X\le J^{7/5}<D_{\rm lev}$. For small weights the excess over $\HH$ is at most
\[
                X\left(\frac{3\cdot8\cdot106}{5\sqrt t}+\frac1{t^{13}}\right)
                          \le X/R^9=D_9\Lambda J .
\]
Using this last allowance in \code{IterateClass.rep\_spec} gives $2D_9\Lambda J$ after the final addition of \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/GaussianGeometryEstimates/LevelPackages/IdealBoundLevel.lean\#L130-L173}{IdealBoundLevel}. In \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/GaussianGeometryEstimates/LevelPackages/StepLevelLam.lean\#L164-L186}{StepLevelLam} the subring membership scale is at most $2\Lambda/t^2$. Multiplying by the small weight costs at most $212\Lambda/t^2\le D_{52}$, so the two contributions still sum to at most $2D_{52}$. This leaves the translation and congruence precision $D_{60}$ intact.

\secnew{From arithmetic errors to the length comparison}\label{last}
Use the size bound $W$ from \eqref{tree} in the reduction and evaluation estimates of \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/GaussianGeometryEstimates/LevelPackages/ExplicitBoundsCondition.lean\#L30-L68}{ExplicitBoundsCondition} and \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/GaussianGeometryEstimates/LevelPackages/ExplicitBounds.lean\#L13-L31}{ExplicitBounds}. We keep the errors before their common enlargement in those estimates. The normalization divisor is $\sigma J$, where the level data give $\sigma\ge0.57\Lambda$ and $\sigma^3\le p$.

\hd{Slopes and matrix inequality.}
The upper and lower error sums in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/GaussianGeometryEstimates/LevelPackages/LogFinrankLeDegLog.lean\#L65-L163}{LogFinrankLeDegLog} are $D_{10}+D_4+D_{40}$ and $D_4+D_7+D_{10}$, both at most $3D_4$. Thus the slope error is at most $3D_4J$. The subadditivity error 4 is bounded by $D_4J$.

For \code{lamLeMul} in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/GaussianGeometryEstimates/LevelPackages/DegLogLeMatrix.lean\#L68-L122}{DegLogLeMatrix} take $h'=\lceil D_4\rceil$, so $D_4\le h'\le2D_4$. For $a_0\le R\Lambda$, $y\le a_0+h'$ and dimension error $\delta_{\rm dim}\le R^{-60}$ the expression to bound before multiplying by $J/h'$ is
\[
 \begin{aligned}
   &D_{10}y+R^{11}\Lambda(D_{60}+h'/R^{15}+\delta_{\rm dim})+D_{40}\\
   &\hspace{14mm}{}+2D_9\Lambda+\tfrac12(h')^2+D_{10}(2a_0+h')+R^{-60}.
 \end{aligned}
\]
The term $R^{11}\Lambda h'/R^{15}$ equals $h'D_4$, and $(h')^2/2\le h'D_4$. Divide the remainder by $h'D_4\ge\Lambda^2/R^8$. Its ratio is at most
\[
                  5/R+2/R^6+2/R^{41}+1/R^{32}+1/R^{52}<2 .
\]
The full expression is bounded by $4h'D_4$. The Liouville error in \code{addLeMul\_13} of \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/GaussianGeometryEstimates/LevelPackages/ZModMembership.lean\#L147-L165}{ZModMembership} is therefore bounded by
\[
                  (8D_4+2D_4+5D_{10}+7D_{60})J\le11D_4J .
\]

\hd{The distinguished factor.}
The middle error in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/GaussianGeometryEstimates/LevelPackages/LogBound.lean\#L208-L231}{LogBound} costs $5D_5J$ and the two relative distances add to at most $30/R^4$. Since the actual coefficient is $g_*N_s\le1$, the product of the logarithm of the numerator and the scaled coefficient is bounded by $3J\Lambda$. Thus the factor error is at most
\[
                90D_4J+5D_5J\le91D_4J .
\]
Dividing by $\sigma J$ and using $91/0.57<256$ permits a common error per unit of expression size
\begin{equation}\label{terminal}
                              \eps_4=256/R^4.
\end{equation}
This covers the slope, matrix and factor comparisons, as well as the reduction error $6/R^4$ of \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/GaussianGeometryEstimates/LevelPackages/ZModMembership.lean\#L147-L165}{ZModMembership}.

\clearpage
\hd{Adding the rule errors.}
The lower bound of \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/GaussianGeometryEstimates/LevelPackages/EvalLeMul.lean\#L17-L66}{EvalLeMul} charges by the number of leaves. In \code{atomLeMul} of \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/GaussianGeometryEstimates/LevelPackages/RelBound.lean\#L29-L77}{RelBound} each expanded atom has at most $5B+2$ leaves. The total size of each list of subexpressions in this application is at most $W$. The two slope estimates cost at most $3W\eps_4$ each, giving $7W\eps_4$ with one further error. In \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/AbcPolynomialMethod/TowerConstants/SubmoduleRelativeInequalityAt.lean\#L327-L331}{SubmoduleRelativeInequalityAt} the intersection involving $P$ costs $3W\eps_4$ more. There is one distinguished factor, so the factor cost is at most $10W\eps_4$. The slope lower bound and the Liouville remainder together add $3W\eps_4$. Undoing the rule scale gives $13W\eps_4/N_s$.

In passing through reduction, the change in each relative length is at most $2W\eps_4$. Write $c$ for the scaled factor coefficient and $\gamma'$ for the scaled degree threshold. Both lie in $[0,1]$. The additional error in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/GaussianGeometryEstimates/LevelPackages/SumMapMulLeftSum.lean\#L26-L36}{SumMapMulLeftSum} is bounded by
\[
        (|c-\gamma'|+2c)\,2W\eps_4\le6W\eps_4 .
\]
The total error is therefore at most $(13/N_s+6)W\eps_4\le1/m$ by \eqref{budget}.

\hd{Choice of primes and conversion.}
For the avoidance integer we use $\log f(N)\le3H<KJ\le RJ$. The point conditions in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/GaussianGeometryEstimates/LevelPackages/AevalDistinct.lean\#L21-L64}{AevalDistinct} use at most 22 components, one rule and $g_*N_s\le1$. The small-point coefficient cost is $R^{12}$, as checked in Section~\ref{comparison}. Thus the prime selection in \Uref{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/11-abc-roth-subspace-class-groups/src/P/AbcPolynomialMethod/TowerConstants/ArithmeticPrimeCondition.lean\#L39-L85}{ArithmeticPrimeCondition} restricted to this rule uses the size $W$ and the avoidance bound $KJ$. Its first prime is chosen before the rational points, and its second avoids $qf(N)$. Since $\sigma\ge0.57\Lambda\ge m$ and $L\le\sigma$, the prime and scale conditions of Section~\ref{comparison} hold. The local conversion in Section~\ref{box} multiplies the rule error by at most $F_* /(1-e)$, giving $1/K$. This is the fixed-parameter calculation for \eqref{ineq} and the two length tests.

\hd{Reproduction.}
Run \code{python -B anc/check.py} from the source directory. The script uses the Python standard library. It computes the ten cost sequences, the rational degree surplus, the box and rule sizes, the exponent comparisons and the cutoff in \eqref{numeric}.

\end{document}